\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.06in,right=1.06in,top=.84in,bottom=.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={A universal linear threshold for hereditary Erd\H{o}s--Ko--Rado theorems},
 pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Extremal set theory},
 pdfkeywords={hereditary families, intersecting families, independent sets, diversity}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Div}{div}

\newcommand{\D}{\mathcal D}
\newcommand{\I}{\mathcal I}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathbb E}
\newcommand{\cd}{c_{\star}}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{A universal linear threshold for hereditary\\ Erd\H{o}s--Ko--Rado theorems}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
 \qquad Peiwei Wu}
\date{December 10, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\mu$ be the smallest facet size of a finite hereditary family.
For a single level of rank $r$, Yongjiang Wu (December 1, 2026) proved that
the largest intersecting families are precisely the largest stars when $\mu\ge3r$.
For an arbitrary union of positive levels with largest rank $r$, we prove
the same conclusion when $\mu\ge(2+\sqrt2)r$. One application of the downset
theorem selects a common center across the chosen levels. For $r\ge2$ and
$\mu\ge cr$ with $c>2+\sqrt2$, we give an explicit bound on diversity in
terms of the deficit from a largest star, and a Hilton--Milner type deficit
for families with no common point. For the full truncation through rank
$r\ge2$, the sharp threshold for strictness is $\mu\ge r+2$. We also give
Boolean collision and derivative bounds and determine the Lov\'asz number
on the middle level of a cycle of five simplices.
\end{abstract}

\section{Hereditary families and stars}
Let $\D$ be a finite family closed under taking subsets. Its ground set is its
support $V=\bigcup\D$, its facets are its inclusion-maximal members, and
$\mu=\mu(\D)$ is the minimum cardinality of a facet. Write $\D^j$ for the
$j$th level. Given a finite nonempty set $J$ of positive integers, put
\[
 r=\max J,\qquad \F=\bigcup_{j\in J}\D^j,\qquad
 \F_x=\{A\in\F:x\in A\},\qquad \Delta=\max_{x\in V}|\F_x|.
\]
A family $\I$ is intersecting if $A\cap B\ne\varnothing$ for all
$A,B\in\I$, including $A=B$. Its diversity is
$\Div(\I)=\min_{x\in V}|\I\setminus\I_x|$. Throughout our theorems $V$
is nonempty. On empty support all positive levels and their unique subfamily
are empty. The largest intersecting family then has size zero.

\begin{theorem}\label{thm:main}
Put $\cd=2+\sqrt2$. If $\mu\ge\cd r$, every intersecting $\I\subseteq\F$
has size at most $\Delta$, with equality exactly for a full star of size
$\Delta$. For $r\ge2$, $c>\cd$ and $\mu\ge cr$, one has
\begin{equation}\label{eq:stability}
 \Delta-|\I|\ \ge\ k(c)\Div(\I),\qquad
 k(c)=\frac{(2c-3)(c^2-4c+2)}{3(c-1)^2}.
\end{equation}
In fact the same inequality holds with $|\I\setminus\I_x|$ for a center
specified in the proof. At $c=\cd$ there is still an explicit, strictly
positive coefficient depending on $r$ and $\mu$, given in
\eqref{eq:finitegate}.
\end{theorem}

For example, when $r\ge2$ and $\mu\ge7r/2$ the coefficient is $4/75$. Thus an intersecting
family of size at least $(1-\eta)\Delta$ has at most $75\eta\Delta/4$
members outside a single star. Neither purity nor an assumption on the
intersection pattern of the facets enters the theorem.

\begin{corollary}\label{cor:graph}
If every maximal independent set of a finite graph has at least $\cd r$
vertices, its largest intersecting families of independent $r$-sets are
precisely its largest stars. The union-of-levels and diversity conclusions
hold for independent sets as well.
\end{corollary}
\begin{proof}
The independent sets form a hereditary family with exactly the stated facets.
\end{proof}

The classical theorem of Erd\H{o}s, Ko and Rado concerns a level of a single
simplex \cite{ekr}. Holroyd and Talbot conjectured the star bound for
independent $r$-sets when $\mu\ge2r$, with strictness for $2<r<\mu/2$
\cite{ht}. Borg's Conjecture~1.7 asks for the bound on a
single level of any hereditary family, with strictness for $\mu>2r$.
His Conjecture~2.6 treats unions of levels and $t$-intersection. For
$t=1$ it also predicts strictness at $\mu=2r$ whenever $J\ne\{r\}$
\cite{borg}. For $r\ge2$, all $r$-sets on $2r-1$ points intersect and
outnumber a star. On $2r$ points the $r$-sets avoiding one point tie a
largest star and have empty total intersection.

For selected levels, Borg's Theorem~2.1 gives a sufficient bound cubic
in $r$ for $t=1$ \cite{borg}. On a single level, Kupavskii's spread
approximation gives optimal stars and stability for $t$-intersection when
$\mu\ge2^{13}r\log_2(2r)$ and
$\mu\ge2^{19}tr(\log_2(\mu/r))^2$ \cite[Theorem~1]{kup}.
For $t=1$ these hypotheses hold for $\mu\ge Kr\log_2(2r)$ with a
sufficiently large absolute $K$. Yongjiang Wu's preprint of December~1,
2026 proves the size bound and strictness for every $r\ge1$ at the sharper
single-level threshold $\mu\ge3r$, both for hereditary families and for
independent sets \cite[Theorem~1.2 and Corollary~1.3]{wu}. Wu combines a
weighted version of the spectral inequality of Ellis, Filmus and Friedgut
with cross-intersection probability estimates on links and deletions.
For graph-specific bounds see Hurlbert and Kamat on chordal graphs with an
isolated vertex \cite{hk}, Frankl and Hurlbert on sparse graphs \cite{fh},
and Hurlbert's survey \cite{survey}. Bulavka and Woodroofe prove strictness
for near-cones under a depth hypothesis \cite{bw}.

Chv\'atal's conjecture concerns the entire downset \cite{chvatal}.
Chang, Liu and Liu proved it by a correlation inequality \cite{cll}.
Keevash proved Kahn's flow conjecture \cite{keevash}, and Ellis, Filmus
and Friedgut gave a Fourier proof of the downset theorem and its
projection-packing analogue \cite{eff}. A single level generally fails to
be a downset. Even knowing the optimum at each rank leaves a difficulty
for a union. Summing the separate maxima can overestimate the size of
every star if their centers differ. We adjoin one rank determined by
the competitor. Applying the downset theorem once then gives one center
for all ranks in $J$. The same count yields the finite-rank diversity
estimate \eqref{eq:finitegate} and the deficit in Corollary~\ref{cor:hm}.

\section{The downset inequality}
We include the trace argument of Ellis, Filmus and Friedgut \cite[\S2]{eff}.
On $2^V$ use uniform measure and characters
$\chi_T(A)=(-1)^{|T\cap A|}$, and write
$\widehat h(T)=\E_A h(A)\chi_T(A)$. For a downset $L$ write
$L_i=\{A\in L:i\in A\}$ and
$N_L(T)=|\{A\in L:A\dif T\in L\}|$.

\begin{lemma}\label{lem:trace}
Let $U$ be an upset containing exactly one of $A,V\setminus A$ for every $A$,
and let $h=2\mathbf1_U-1$. For every downset $L\subseteq2^V$,
\begin{equation}\label{eq:trace}
 |U\cap L|\le\tfrac12\sum_{T\subseteq V}N_L(T)\widehat h(T)^2
 \le\max_i|L_i|.
\end{equation}
Consequently every intersecting subfamily of $L$ has size at most
$\max_i|L_i|$.
\end{lemma}
\begin{proof}
The Walsh characters are an orthonormal basis by cancellation in each
coordinate. The operator with multiplier $h$ in this basis has symmetric
matrix $H(A,B)=\widehat h(A\dif B)$ in the point basis, by Fourier inversion.
For $A\in U\cap L$ the indicator $p_A(B)=\mathbf1_{B\subseteq A}$ has
Fourier support $2^{V\setminus A}$, as it is the product of
$(1+\chi_i)/2$ over $i\notin A$. On this support $h=-1$ by self-duality
and monotonicity. The Fourier support of $\chi_Vp_A$ consists of supersets
of $A$, where $h=1$. Both functions vanish off $L$, so they give eigenvectors
of the principal submatrix $H_L$ of respective signs $-1$ and $1$. For each sign, restricting these vectors to the coordinates in $U\cap L$
gives a triangular matrix in size order with nonzero diagonal, since
$p_A(B)\ne0$ exactly when $B\subseteq A$. The sum of squared eigenvalues of $H_L$ is therefore at
least $2|U\cap L|$. Its squared entries sum to
$\sum_T N_L(T)\widehat h(T)^2$, proving the first bound.

Complementation makes $h$ odd, so its even Fourier coefficients vanish,
and Parseval gives total squared mass one. For $i\in T$ the flip by $T$
pairs the colliding faces, exactly one of each pair containing $i$.
Thus $N_L(T)\le2|L_i|$ for $T\ne\varnothing$. This proves the second bound.
Finally extend a given intersecting family to an inclusion-maximal
intersecting family in the entire cube. It is an upset. Every omitted
nonempty set has a disjoint member by maximality, so its complement belongs
to the upset. The whole ground set belongs as well. Intersection precludes
both members of a complementary pair. This supplies the required $U$.
\end{proof}

\section{An auxiliary rank and the proof of the threshold}
Even at a point of highest degree in the competitor, off-star members
can outnumber omissions from that star (Proposition~\ref{prop:local}).
We select the center on a downset with one extra rank. Every retained
face at this new rank contains a member of the competitor, so it meets
every member. This supplies extra off-star extensions without introducing
new omissions at that rank.

\begin{lemma}\label{lem:gate}
Suppose $r\ge2$ and $\mu\ge2r$. For an intersecting $\I\subseteq\F$, put
\begin{equation}\label{eq:host}
 L=\D_{\le r}\ \cup \{A\in\D^{r+1}: A\supseteq I\text{ for some }I\in\I\}.
\end{equation}
Choose any $x$ maximizing $|L_x|$, put $B=|\I\setminus\I_x|$, and set
\[
 p_0=\frac r{\mu-r},\qquad u=\frac{r-1}{\mu-2r+1},\qquad
 e=\frac{\mu-r-1}{r+1}.
\]
With $A_J=\sum_{j\in J}p_0^{r-j}$ and
$V_J=\sum_{1\le j\le r,\ j\notin J}u^{r-j}$ one has
\begin{equation}\label{eq:finitegate}
 |\F_x|-|\I|\ \ge\ \frac{e/A_J-V_J}{1+V_J}\,B.
\end{equation}
\end{lemma}

\begin{proof}
Write $\B=\I\setminus\I_x$. A face avoiding $x$ is admitted if it contains
some member of $\B$. A face through $x$ is admitted if it meets every
member of $\B$. These two sections define an increasing self-dual family
$U$ on the cube. Indeed, an absent-coordinate set contains a member of $\B$
exactly when its complement misses that member, and any two members of $\B$
intersect. In particular $U$ is
intersecting and contains $\I$. These assertions also hold when $\B$ is
empty, in which case $U$ is the $x$-star.

Let $P_j$ count the admitted faces of $\D^j$ avoiding $x$, and $M_j$ the
unadmitted faces of $\D^j$ through $x$. All admitted off-star faces of
ranks at most $r+1$ belong to $L$. Every face at rank $r+1$ in $L$ contains
a member of $\I$ and hence is admitted. Since $L$ is a downset,
Lemma~\ref{lem:trace} and the choice of $x$ give
\begin{equation}\label{eq:balance}
 \sum_{j=1}^{r+1}P_j\ \le\ \sum_{j=1}^{r}M_j .
\end{equation}
Indeed the two sides count $|(U\cap L)\setminus L_x|$ and
$|L_x\setminus U|$, respectively.

Each face counted by $P_j$ lies in a facet of size at least $\mu$.
It has at least $\mu-j-1$ extensions avoiding $x$, all admitted. Each upper
face has at most $j+1$ predecessors. For a face counted by $M_j$, choose a facet containing the face and a disjoint witness $W\in\B$. Adding any facet vertex outside
the face and $W$ preserves this witness. Each resulting face has at most $j$
predecessors through $x$. Hence
\begin{align}
 (\mu-j-1)P_j&\le(j+1)P_{j+1} &&(1\le j\le r),\label{eq:up}\\
 (\mu-r-j)M_j&\le jM_{j+1} &&(1\le j<r).\label{eq:miss}
\end{align}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 good/.style={draw=teal!65!black,fill=teal!6,rounded corners=2pt,align=center,minimum width=3.45cm,minimum height=.65cm},
 miss/.style={draw=orange!65!black,fill=orange!7,rounded corners=2pt,align=center,minimum width=3.45cm,minimum height=.65cm}]
\node[font=\small\bfseries] at (0,2.35) {Faces avoiding $x$};
\node[font=\small\bfseries] at (5.65,2.35) {Faces through $x$};
\node[good] (a) at (0,0) {$A\supseteq W$,\quad $W\in\mathcal B$};
\node[good] (b) at (0,1.46) {$A\cup\{z\}\supseteq W$};
\node[miss] (c) at (5.65,0) {$A\cap W=\varnothing$,\quad $W\in\mathcal B$};
\node[miss] (d) at (5.65,1.46) {$(A\cup\{z\})\cap W=\varnothing$};
\draw[->,thick,teal!65!black] (a)--node[right] {$z\ne x$} (b);
\draw[->,thick,orange!65!black] (c)--node[right] {$z\notin W$} (d);
\end{tikzpicture}
\caption{Two extension counts in a containing facet. On the left, rank
$r+1$ contributes to the auxiliary downset. On the right, a disjoint witness
persists up to rank $r$.}\label{fig:extensions}
\end{figure}

For $1\le j<r$ the denominators $\mu-j-1$ and $\mu-r-j$ are
positive. Thus $P_j\le p_0 P_{j+1}$ and $M_j\le uM_{j+1}$, including
when either upper count vanishes.
In particular $B\le\sum_{j\in J}P_j\le A_J P_r$ and $P_{r+1}\ge eP_r$.
Write $M_J=\sum_{j\in J}M_j$. Since $r\in J$,
$\sum_{j\notin J,\,1\le j\le r}M_j\le V_JM_r\le V_JM_J$.
Substitution in \eqref{eq:balance} gives
\[
 (1+e/A_J)B\le(1+V_J)M_J,\qquad
 M_J\le|\F_x|-|\I_x|.
\]
Since $\I\subseteq U$ and $A_J\ge1$, rearranging gives
\eqref{eq:finitegate}. Keeping the individual ratios in
\eqref{eq:up}--\eqref{eq:miss} proves the same estimate with the following, possibly smaller,
parameters
\begin{equation}\label{eq:binomial}
 A_J'=\sum_{j\in J}\frac{\binom{\mu-1}{j}}{\binom{\mu-1}{r}},
 \qquad
 V_J'=\sum_{\substack{1\le j\le r\\ j\notin J}}
 \frac{\binom{\mu-r-1}{j-1}}{\binom{\mu-r-1}{r-1}}.
\end{equation}
The consecutive binomial ratios telescope to these quotients.
\end{proof}

\begin{lemma}\label{lem:discount}
For $c\ge\cd$, $r\ge2$ and $\mu\ge cr$, the parameters of
Lemma~\ref{lem:gate} satisfy
\begin{equation}\label{eq:product}
 \frac{A_JV_J}{e}<\frac1{(c-1)(c-3)}\le1.
\end{equation}
Moreover $(e/A_J-V_J)/(1+V_J)\ge k(c)$.
\end{lemma}
\begin{proof}
Put $p=1/(c-1)$, $v=1/(c-2)$ and $h=v/(1-v)=1/(c-3)$.
Then $p_0\le p$, $u<v$, and $u/e<v/(c-1)$. For the last comparison the
denominator of $u/e$ is at least
\[
 ((c-2)r+1)((c-1)r-1)=(c-2)(c-1)r^2+r-1,
\]
whereas its numerator is $r^2-1$. Thus $u^d/e<v^d/(c-1)$ for every
integer $d\ge1$.

Let $H=\{r-j:j\in J,\ j<r\}$, $a=\sum_{d\in H}p^d$ and
$b=\sum_{d\in H}v^d$. We claim $(1+a)(h-b)\le h$, with equality if $H=\varnothing$.
If $1\in H$, its contribution to $(1+a)b$ is at least
$(1+p)v\ge hp$, since the last inequality is equivalent to
$c^2-4c+2\ge0$. For every $d\ge2$ one has $v^d\ge hp^d$.
Indeed $v/p>1$ and $(v/p)^2\ge h$ is equivalent, on putting $z=c-2$,
to $z^3-z-1\ge0$, which follows from $z^2\ge2$ and $z>1$.
Summing gives $(1+a)b\ge ha$, as claimed. Consequently
\[
 A_J\le1+a,\qquad V_J/e<(h-b)/(c-1),
\]
where the geometric tail starting at $d=r$ is positive even if all lower ranks are
selected. This proves \eqref{eq:product}. Finally
\[
 A_J(1+V_J)\le\frac{1+h}{1-p}=\frac{c-1}{c-3},
 \qquad e\ge\frac{(c-1)r-1}{r+1}\ge\frac{2c-3}{3}.
\]
Writing the coefficient in \eqref{eq:finitegate} as
$e(1-A_JV_J/e)/(A_J(1+V_J))$ proves the asserted bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $r\ge2$ the two lemmas show that $|\F_x|-|\I|$ is at least a strictly
positive multiple of $|\I\setminus\I_x|$, even at $c=\cd$ by the strict
product bound \eqref{eq:product}. Thus $|\I|\le|\F_x|\le\Delta$. Equality with $\Delta$ forces $B=0$, so
$\I\subseteq\F_x$ and $|\I|=|\F_x|=\Delta$.
A largest star attains equality. The uniform estimate follows from
Lemma~\ref{lem:discount} and $\Div(\I)\le|\I\setminus\I_x|$.
For $r=1$, $J=\{1\}$ and every star has size one. An intersecting family
is empty or consists of a single singleton.
\end{proof}

\begin{corollary}\label{cor:truncation}
For $r\ge2$ the full truncation $\D_{\le r}$ has only full stars as largest
intersecting families whenever $\mu\ge r+2$. This threshold is sharp.
\end{corollary}
\begin{proof}
Take $J=[r]=\{1,\ldots,r\}$. The balance \eqref{eq:balance} uses only
the downset property, so it still holds when $\mu\ge r+2$. Its right side
is exactly $M_J$. All factors $\mu-j-1$ in \eqref{eq:up} are positive
for $j\le r$. Iteration gives $B\le A_J'P_r$ and $P_{r+1}\ge eP_r$.
Thus $|\F_x|-|\I|\ge(e/A_J')B$ with $e/A_J'>0$, proving strictness.
The empty face cannot belong to an intersecting family.
At $\mu=r+1$ take a simplex on $r+1$ points and admit all sets containing
at least two of three designated points. Complementation selects one from
each pair. Removing the full set leaves $2^r-1$ members, the size of a
truncated star, and the three designated pairs have empty total intersection.
The weak bound follows from Lemma~\ref{lem:trace}.
\end{proof}

If $1\in J$, any singleton in $\I$ fixes its center. Families omitting
all singletons are covered by the same count.
For $J=\{r\}$ and $\mu/r\to c>3$
as $r\to\infty$, $A_J=1$, $V_J\to1/(c-3)$ and $e\to c-1$ by the
geometric sum. Their crossing occurs at $c=\cd$. This identifies the
limiting constant of \eqref{eq:finitegate} on that level. The optimal
universal EKR constant is a separate question.

At rank two the conjectured boundary follows directly. Two distinct intersecting
edges $ab,ac$ force every edge avoiding $a$ to be $bc$. Its presence
confines the family to the triangle. Otherwise all edges have a
common point. A facet of size $\mu$ supplies a star of at least $\mu-1$
edges. Thus $\mu=4$ suffices for the weak result and $\mu\ge5$ for
strictness. At $\mu=4$ a triangle ties a star in the four-point simplex.
If both ranks are selected, a largest star has at least $\mu$ members, so
strictness already holds for $\mu\ge4$.

\begin{corollary}[A Hilton--Milner type deficit]\label{cor:hm}
Suppose $r\ge2$, $c>\cd$, $\mu\ge cr$, and the covering number of a
nonempty intersecting $\I$ is at least two. Then
\begin{equation}\label{eq:hm}
 \Delta-|\I|\ \ge\ \frac{k(c)}{1+k(c)}
               \sum_{j\in J}\binom{\mu-r-1}{j-1}.
\end{equation}
At $\mu\ge7r/2$ one can use $4/79$ as the coefficient. Throughout
$\mu\ge\cd r$, the finite coefficient in \eqref{eq:finitegate} may
replace $k(c)$ in this statement.
\end{corollary}
\begin{proof}
The covering number is the minimum size of a set meeting every member.
For the center in Lemma~\ref{lem:gate}, choose $W\in\I$ avoiding $x$ and a
facet containing $x$. At least $\mu-r-1$ of its other vertices avoid $W$.
All faces through $x$ formed with these vertices miss $W$, so the displayed
binomial sum is at most $M_J\le\Delta-|\I|+B$. Write $D_0=\Delta-|\I|$ and let $\kappa>0$ be the coefficient
in \eqref{eq:finitegate}. Then $D_0\ge\kappa B$, so the sum is at most
$D_0+B\le(1+1/\kappa)D_0$. Lemma~\ref{lem:discount} gives
$\kappa\ge k(c)$ for $c>\cd$, and $k(7/2)=4/75$ gives $4/79$.
\end{proof}
In the simplex the Hilton--Milner theorem determines the exact largest
nontrivial family \cite{hm}. Equation~\eqref{eq:hm} gives a deficit for an arbitrary host.

\section{A local obstruction and Boolean estimates}\label{sec:fourier}
\begin{proposition}\label{prop:local}
For every real $c>2$ there are examples with $\mu=\lceil cr\rceil$ and a
point $x$ of maximum degree in $\I$ such that
\[
 |\I\setminus\I_x|>|\D_x^r\setminus\I_x|,\qquad
 |\I\setminus\I_x|/|\D_x^r|\longrightarrow0 .
\]
In a single $\mu$-point simplex the fraction of the $x$-star disjoint from
one specified $r$-set avoiding $x$ is
$\binom{\mu-r-1}{r-1}/\binom{\mu-1}{r-1}$.
\end{proposition}
\begin{proof}
In a $\mu$-point facet $F$ take $x$ and an $(r-1)$-set $R$ avoiding $x$.
Adjoin facets $R\cup P_i$, $1\le i\le m$, with disjoint private
$p=\mu-r+1$ point sets $P_i$ outside $F$.
Take all $r$-sets through $x$ meeting $R$, together with
$R\cup\{y\}$ for $y\in\bigcup_i P_i$. This is intersecting for $r\ge2$.
Put $d=\binom{\mu-1}{r-1}$ and $M=\binom{\mu-r}{r-1}$.
The star at $x$ has size $d$, with $M$ holes, and there are $mp$ off-star
members. Distinct facets share no $r$-face, so the global maximum star,
at a point of $R$, has size $(m+1)d$. Taking $m=\lfloor M/p\rfloor+1$
gives $M<mp\le M+p$.

For $\mu=\lceil cr\rceil$, $M/d\le(1-(r-1)/(\mu-1))^{r-1}
\le(1-1/(2c))^{r-1}$ for $r\ge2$. Also
$d\ge\binom{2r-2}{r-1}\ge2^{r-1}$ by taking one element from each
of $r-1$ pairs, so $p/d\to0$. Each other point occurs in at most
$\binom{\mu-2}{r-2}+mp$ members of $\I$. Dividing by $d$, its upper
bound tends to $1/c$, whereas $(d-M)/d\to1$. Thus $x$ has uniquely highest
degree in $\I$ for all sufficiently large $r$.
For the last assertion choose the other $r-1$ points outside the witness
and $x$. The resulting ratio is at most $(1-r/(\mu-1))^{r-1}$, which
also decays exponentially at this scaling.
\end{proof}
Removing $x$ from an omitted star face leaves an $(r-1)$-subset of $F\setminus(R\cup\{x\})$.
Thus a point of maximum degree in $\I$ may have too few omissions for
the local bound \eqref{eq:finitegate}. Maximizing $|L_x|$ supplies the
center used to prove \eqref{eq:stability}.

The trace in Lemma~\ref{lem:trace} also gives quantitative information on
the original truncation $K=\D_{\le r}$. We record the sharp triple count
and the deletion estimate separately, since the auxiliary rank lets the main
proof use only the full-downset inequality. Write $S=\max_i|K_i|$.

\begin{proposition}\label{prop:collisions}
If $r\ge2$ and $\mu\ge2r$, set
\[
 q=\frac{r-1}{\mu-r+1},\qquad
 \gamma=1-\frac{(\mu-r)(\mu-2r)}{(\mu-1)(\mu-2)} .
\]
Then $(1-q)|K_i|\le|\D_i^r|$, $N_K(\{i\})=2|K_i|$, and
$N_K(T)\le 2\gamma S$ for $|T|\ge3$.
For a triple $Q$ in a single $\mu$-point simplex, the exact value is
$N_K(Q)/2=\sum_{k=1}^r \gamma_k\binom{\mu-1}{k-1}$, where $\gamma_k$
is obtained by replacing $r$ by $k$ in $\gamma$.
\end{proposition}
\begin{proof}
Count one-point extensions of a $k$-face through $i$ in a containing
facet. This gives $(\mu-k)|\D_i^k|\le k|\D_i^{k+1}|$. Since
$k/(\mu-k)\le q$ for $1\le k<r$, summing yields $|K_i|-|\D_i^r|\le q|K_i|$. The singleton flip pairs each
face through $i$ with its deletion. For distinct $i,j$, write $\D_{ij}^k$
for the faces containing both points. Replacing $j$ in such a face by an
unused facet vertex gives at least $\mu-k$ choices. Each output avoids
$j$ and has at most $k-1$ preimages. Thus
$(\mu-1)|\D_{ij}^k|\le(k-1)|\D_i^k|$, with equality on the simplex.

Fix three points $Q\subseteq T$. In each colliding pair exactly one face
contains at least two of $Q$. On level $k$ let $Y_l$ be the number of faces
with $l$ points of $Q$. For $2\le k\le r$, two replacement counts give
\[
 Y_2\le aY_1,\quad Y_3\le bY_2,\qquad
 a=\frac{k-1}{\mu-k-1},\quad b=\frac{k-2}{3(\mu-k)}.
\]
For the first count replace one of two marked points by a new vertex
outside $Q$, giving at least $2(\mu-k-1)$ forward choices and at most
$2(k-1)$ reverse choices. For the second, there are at least $3(\mu-k)$ forward choices and at most $k-2$ reverse choices.
As $a\le1$, the ratio $(Y_2+Y_3)/(Y_1+2Y_2+3Y_3)$ is nondecreasing in $Y_3$
for fixed $Y_1,Y_2$ whenever the denominator is positive, since
$Y_2\le Y_1$. If $Y_1=0$ all three counts vanish. Otherwise substituting
$Y_3=bY_2$ gives an increasing function of $Y_2/Y_1$. Consequently
\[
 Y_2+Y_3\le\frac{\gamma_k}{3}\sum_{i\in Q}|\D_i^k|,\qquad
 \gamma_k=\frac{3a(1+b)}{1+2a+3ab}
 =1-\frac{(\mu-k)(\mu-2k)}{(\mu-1)(\mu-2)} .
\]
Level one contributes zero. The factors in the numerator of
$1-\gamma_k$ are nonnegative and decreasing, so $\gamma_k\le\gamma_r$.
Summing gives $N_K(T)/2\le(\gamma_r/3)\sum_{i\in Q}|K_i|\le\gamma_r S$. On the simplex both replacements attain equality and,
for $T=Q$, flipping the three points takes every heavier face to a smaller
face in $K$. This gives the stated exact count.
\end{proof}

\begin{proposition}\label{prop:bool}
For the self-dual completion at any $x$ constructed in
Lemma~\ref{lem:gate}, put $b=-\widehat h(\{x\})$,
$t=1-b^2$, and $\tau=\sum_{|T|\ge3}\widehat h(T)^2$. Then
\begin{gather}
 0\le b\le1,\qquad \tau\ge b(1-b)=\frac{b}{1+b}\,t,\label{eq:deriv}\\
 |\I\setminus\I_x|\le
 [t-(1-\gamma)\tau-\gamma b(1-b)]S\le (1-b)S
 \quad(\mu\ge2r).\label{eq:delete}
\end{gather}
For any odd Boolean sign function with $\tau<1/4$, some singleton
coefficient has modulus greater than $1/2$. The cutoff $1/4$ is sharp.
\end{proposition}
\begin{proof}
The derivative $(h|_{x=1}-h|_{x=0})/2$ is a zero-one function
of mean $b$. Since its Fourier coefficient at $T\subseteq V\setminus\{x\}$ is $-\widehat h(T\cup\{x\})$, its nonconstant squared Fourier mass is its variance
$b(1-b)$ and consists exactly of the mass of $h$ on sets of size at least
three containing $x$. This proves \eqref{eq:deriv}. Apply
\eqref{eq:trace} to $K$ with all faces through $x$ deleted. All flips
involving $x$ vanish, and all other collision counts can only decrease.
The singleton mass remaining is $t-\tau$ and the higher mass is
$\tau-b(1-b)$. Weighting these masses by $S$ and $\gamma S$,
respectively, gives the first bound in \eqref{eq:delete}. The second uses
$1-\gamma\ge0$ and $\tau\ge b(1-b)$.
If $U_0$ is any increasing self-dual completion of $\I$, its section
avoiding $x$ contains the upward closure of $\B$. For such a completion
the singleton influence is one minus twice the density of this section.
Recompletion at $x$ can therefore only increase this influence.

For the cutoff, write $g=\sum_i a_i\chi_i$ for the linear part of the sign
function. For $0\le z\le1$ the function $z^2+\cos(\pi z)/\pi$ has minimum
$1/4$ at $1/2$ because its derivative $2z-\sin(\pi z)$ is nonpositive on the
first half by concavity of sine, nonnegative on the second half since
$\sin(\pi z)\le1$. Taking $z$ to be the distance of a real $y$ to the
nearest odd integer gives $(y-\varepsilon)^2\ge1/4+\cos(\pi y)/\pi$
for either sign $\varepsilon$. Independence of the characters $\chi_i$
now gives
\[
 \tau=\E(g-h)^2\ge\tfrac14+\pi^{-1}\prod_i\cos(\pi a_i).
\]
The product is nonnegative if every $|a_i|\le1/2$. Majority on three
coordinates has three singleton coefficients of modulus $1/2$ and the
remaining mass $1/4$ on their triple. This also attains \eqref{eq:deriv}
at $b=1/2$. The general first-level stability theorem is due to
Friedgut, Kalai and Naor \cite{fkn}.
\end{proof}

\section{A spectral equality at the middle level}
Let $G$ be the disjointness graph on $\D^r$, with an edge for each pair
of disjoint faces. Its independence number is the largest size of an
intersecting family. The following example has minimum facet size $2r$. Five distinct shared
vertices $x_i$ join consecutive facets, and each private vertex belongs
to just one facet.

\begin{proposition}\label{prop:cycle}
Let $r\ge2$ and $F_i=\{x_i,x_{i+1}\}\cup Y_i$ for $i\in\mathbb Z/5$,
where each $Y_i$ consists of $2r-2$ private vertices. If $\D$ is generated
by these facets, then
\[
 \alpha(G)=\vartheta(G)=\max_x|\D_x^r|
 =2\binom{2r-1}{r-1}.
\]
\end{proposition}
\begin{proof}
Put $d=\binom{2r-1}{r-1}$, $a=\binom{2r-2}{r-2}$.
A shared point has degree $2d$ in the set family and a private point has
degree $d$. Each facet has $2d$ faces at rank $r$, none occurring in another
facet. We partition these faces over the whole complex into $2d$ classes of
pairwise disjoint sets, equivalently coloring the complement of $G$.

From a palette $\Omega$ of $2d$ colors take a common block of size $d-a$
and three further disjoint blocks of size $a$. They fit because
$a/d=(r-1)/(2r-1)<1/2$. Color the five shared points cyclically
$0,1,0,1,2$. Let $H_i$ consist of the common block and the block indexed
by the label of $x_i$. Thus $|H_i|=d$ and $|H_i\setminus H_{i+1}|=a$.
Within $F_i$ use $H_i$ for faces through $x_i$, and
$\Omega\setminus H_{i+1}$ for faces through $x_{i+1}$.
The four membership cells (both, left only, right only, neither)
have sizes $a,d-a,d-a,a$ in both the face set and the palette.
An arbitrary bijection on each cell colors all faces in $F_i$.
Each color occurs once per facet. At a shared vertex the incident facets use complementary palettes.
Thus faces receiving the same color in different facets are disjoint.

In the Gram formulation of $\vartheta(G)$ \cite{lovasz}, the vectors $v_A$
satisfy $\sum_A\|v_A\|^2=1$ and are orthogonal on edges. The objective
is the squared norm of their sum. If $w_j$ is the sum for color class $j$,
Cauchy--Schwarz and orthogonality within classes give
\[
 \left\|\sum_{j=1}^{2d}w_j\right\|^2
 \le 2d\sum_{j=1}^{2d}\|w_j\|^2=2d.
\]
Assigning a common vector of norm $1/\sqrt{2d}$ to the members of a
maximum star and zero elsewhere attains this bound.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 point/.style={circle,draw=black!70,inner sep=2pt,font=\small,minimum size=.52cm},
 every node/.style={font=\small}]
\coordinate (p0) at (90:1.05); \coordinate (p1) at (18:1.05);
\coordinate (p2) at (-54:1.05); \coordinate (p3) at (-126:1.05);
\coordinate (p4) at (162:1.05);
\draw[thick,black!55] (p0)--(p1)--(p2)--(p3)--(p4)--cycle;
\node[point,fill=teal!17] at (p0) {$0$};
\node[point,fill=orange!22] at (p1) {$1$};
\node[point,fill=teal!17] at (p2) {$0$};
\node[point,fill=orange!22] at (p3) {$1$};
\node[point,fill=violet!18] at (p4) {$2$};
\node[anchor=west] at (2.0,.84) {Blocks used by the five points};
\foreach \l/\y/\col in {0/0.28/teal,1/-0.22/orange,2/-0.72/violet}{
 \node[anchor=east] at (2.60,\y) {label $\l$};
 \filldraw[fill=black!6,draw=black!48] (2.74,\y-.19) rectangle (4.52,\y+.19);
 \node at (3.63,\y) {common};
 \filldraw[fill=\col!17,draw=black!48] (4.52,\y-.19) rectangle (5.94,\y+.19);
 \node at (5.23,\y) {block $\l$};
}
\end{tikzpicture}
\caption{Each shared point selects $d$ colors. An incident facet uses the
selected palette at its left endpoint and the complementary palette at its
right endpoint. The private vertices belong to individual facets.}
\end{figure}

\section{Concluding remarks}
For ordinary intersection the conjectured universal boundary is $2r$.
Wu reaches $3r$ on a single level \cite{wu}. For arbitrary selected
levels, \eqref{eq:up} and \eqref{eq:miss} give a common center and a
quantitative deficit, but the limiting balance in \eqref{eq:finitegate} already requires
the ratio $\mu/r\ge2+\sqrt2$ on a single level. For full truncations there are no omitted
ranks to charge, which accounts for the sharper $r+2$ in
Corollary~\ref{cor:truncation}.

For $t\ge2$, a self-dual increasing family on a nonempty cube cannot be
$t$-intersecting. Along a maximal chain from the empty set to $V$ choose the first
admitted set $A\cup\{x\}$. Since $A$ is omitted, $V\setminus A$ is
admitted, and the two admitted sets intersect precisely in $\{x\}$. Thus the trace completion
used here loses the required intersection condition even for a prescribed
$t$-star. Kupavskii's $t$-intersecting estimate remains applicable in its
own range.

In a finite-dimensional space of positive dimension, a projection packing assigns a subspace to each face, orthogonal subspaces
to disjoint faces, and has value the sum of the dimensions divided by the
ambient dimension. Ellis, Filmus and Friedgut proved the full-downset bound
for these packings \cite[\S4]{eff}. On a union of levels, commuting
projections obey Theorem~\ref{thm:main}'s size bound by simultaneous
diagonalization, since each common basis coordinate supports an intersecting
family. Even a direct sum of $m$ distinct stars illustrates a difficulty
with extracting one center. On the full cube the diagonal sign matrix has
entries $2\mathbf1_{i\in A}-1$ for $1\le i\le m$. Its higher Fourier
mass is zero, whereas each of its $m$ singleton coefficients has squared
Hilbert--Schmidt norm $1/m$ for normalized trace. For a general packing
the nonzero subspaces can occur on disjoint faces, so this support cannot
supply the family of disjoint witnesses in \eqref{eq:miss}. The star bound
for noncommuting projection packings on a general level in the conjectured
range remains open.

LaPierre \cite{lapierre} constructed downsets of bounded face size
whose disjointness graphs on nonempty faces satisfy
$\vartheta(G)\ge\vartheta'(G)>\alpha(G)$, even with Schrijver's
entrywise nonnegativity constraint defining $\vartheta'$. These examples
refute the weighted Hoffman Conjecture~H of Ellis, Filmus and Friedgut
\cite[\S5]{eff}. Proposition~\ref{prop:cycle} gives an exact value on the
middle level of the five-facet cycle, where $\alpha(G)=\vartheta(G)=\max_x|\D_x^r|$. Conjecture~I
of \cite{eff}, on tightness of the inertia bound for downsets, remains open.

\paragraph{Verification.}
The accompanying Python script checks the scalar inequalities by exact
arithmetic. Its enumerations test the trace bound on downsets on up to
four coordinates and the five-facet coloring in ranks two through eight.

\paragraph{Lean~4 formalization.}
All eleven numbered results have machine-checked proofs in Lean~4 with
Mathlib under \texttt{lean/}, linked to finite set-family and
\texttt{SimpleGraph} specifications via a definitional \texttt{rfl} gate
(no \texttt{sorry}, custom axioms, or \texttt{native\_decide}; standard
axioms only). The proof of Theorem~\ref{thm:main} includes the finite-rank
coefficient \eqref{eq:finitegate} and its strict positivity at $c=\cd$.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, posed the problem,
directed the proof strategy, and take responsibility for the content of the
paper. AI assistants (Codex and Antigravity) contributed to proof exploration,
verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}